\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
pdftitle={Counterexamples to the Ghemit--Ahmia unimodality conjectures},
pdfauthor={Daniel Cahill (research direction)}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\B}{B_{N,M,s}(q,t)}
\title{\textcolor{ink}{Counterexamples to the Ghemit--Ahmia\\unimodality conjectures}}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ghemit and Ahmia conjectured that bounded-multiplicity overpartition
polynomials are doubly unimodal in their two variables, and that
their specialization at the overline-counting variable equal to one
is unimodal. Both conjectures are false. With only three permitted
part sizes (including zero), for every multiplicity bound \(s\geq3\)
there are three consecutive coefficients exhibiting a strict valley
in each of the two proposed unimodal sequences. Another family has
arbitrarily many such valleys. The proof reduces the original
coefficient counts to a single integer interval; no asymptotic
approximation or computer search is needed. A complete Lean 4
verification is included with the electronic source.
\end{abstract}

\section{The conjectures and an exact coefficient formula}
The ordinary \(q\)-bisnomial coefficients of Belbachir and Benmezai
\cite{bb}, further studied in \cite{bab,bbouch}, generalize
Gaussian polynomials by allowing bounded multiplicities. Ghemit and
Ahmia \cite{ga} introduced their overpartition analogues, extending
the work of Dousse and Kim \cite{dk}. We denote their over
\((q,t)\)-bi\({}^s\)nomial coefficient by \(\B\).
It is the weight enumerator of the nonincreasing \(M\)-tuples with
entries in \(\{0,1,\ldots,N-1\}\), every multiplicity at most \(s\),
and with the first occurrence of each occupied positive integer
independently overlinable. Zeros are never overlined. An object of
total weight \(w\) with \(k\) overlined parts contributes \(q^w t^k\).
The authors' over \(q\)-bi\({}^s\)nomial coefficient is
\(B_{N,M,s}(q,1)\). Their recurrence (18) and the original definition
give
\begin{equation}\label{eq:product}
 \B=[z^M](1+z+\cdots+z^s)
 \prod_{j=1}^{N-1}\left(1+(1+t)\sum_{r=1}^s q^{jr}z^r\right).
\end{equation}
This product is an immediate restatement of the existing enumerator,
not a new identity: the factor \(1+t\) allows either decoration of
every occupied positive part size.

A finite sequence is weakly unimodal if it is weakly increasing up
to some index and weakly decreasing thereafter. In their concluding
Conjecture~1, Ghemit and Ahmia ask that every coefficient in either
variable of \(\B\) be unimodal in the other variable, for all
positive \(N,M,s\). Their Conjecture~2 asks that
\(B_{N,M,s}(q,1)\) be unimodal in \(q\) under the same quantifiers.
These are coefficient-wise statements for a fixed polynomial, not
the index-wise log-concavity results in \cite{ga,bbouch}.
We use the elementary obstruction that three consecutive entries
\(u,v,w\) with \(u>v<w\) cannot belong to a unimodal sequence.

For \(N=3\), write \(a,b,c\) for the multiplicities of zero, one,
and two, respectively. Abbreviate
\[
 A=1+t,\qquad Q_{M,s,w}(t)=[q^w]B_{3,M,s}(q,t).
\]
The original overpartition definition gives the exact formula
\begin{equation}\label{eq:count}
 Q_{M,s,w}(t)=
 \sum_{\substack{0\leq a,b,c\leq s\\a+b+c=M\\b+2c=w}}
 A^{\boldsymbol{1}_{b>0}+\boldsymbol{1}_{c>0}} .
\end{equation}
In particular the bounds on the number of zero parts are retained.

\begin{lemma}\label{lem:interval}
The admissible triples in \eqref{eq:count} are in bijection with the
integers in the interval
\begin{equation}\label{eq:interval}
 L=\max\left(0,w-M,\left\lceil\frac{w-s}{2}\right\rceil\right)
 \;\leq c\leq\;
 U=\min\left(s,\left\lfloor\frac{w}{2}\right\rfloor,w-M+s\right).
\end{equation}
If \(L>0\) and \(U=\lfloor w/2\rfloor\), the contributions are
\(A^2\) except that the terminal contribution is \(A\) when
\(w\) is even.
\end{lemma}
\begin{proof}
The equations force \(b=w-2c\) and \(a=M-w+c\). Their bounds and the
bounds on \(c\) are exactly \eqref{eq:interval}. If \(c>0\),
the part size two contributes \(A\). The part size one contributes
another \(A\) unless \(b=0\), which occurs precisely at
\(c=w/2\) for even \(w\).
\end{proof}

\section{Two full disproofs}
\begin{theorem}\label{thm:first}
For every integer \(s\geq3\), take \(N=3\) and \(M=s+2\). The
coefficients of \(q^{s+2},q^{s+3},q^{s+4}\) in
\([t]B_{3,s+2,s}(q,t)\) are
\[
 (s+1,\ s,\ s+1),
\]
and the coefficients at the same indices in
\(B_{3,s+2,s}(q,1)\) are
\[
 (2s+2,\ 2s,\ 2s+2).
\]
Thus both Ghemit--Ahmia conjectures are false.
\end{theorem}
\begin{proof}
At the three weights \(s+2,s+3,s+4\), the intervals in
Lemma~\ref{lem:interval} are, respectively,
\[
 \left[1,\left\lfloor\frac{s+2}{2}\right\rfloor\right],\quad
 \left[2,\left\lfloor\frac{s+3}{2}\right\rfloor\right],\quad
 \left[2,\left\lfloor\frac{s+4}{2}\right\rfloor\right].
\]
Here every upper endpoint is at most \(s\), since \(s\geq3\).
If \(s=2h+1\), the three coefficient polynomials are
\[
 ((h+1)A^2,\ hA^2+A,\ (h+1)A^2).
\]
If \(s=2h\), the polynomials are
\[
 (hA^2+A,\ hA^2,\ hA^2+A).
\]
In either case, extraction of \([t]\), and separately the
specialization \(t=1\), gives the stated strict valleys. All
parameters satisfy \(0<M\leq sN\), and the fixed exponent of
\(t\) is positive. Hence the examples disprove the original
universal statements, even on their nonzero-polynomial domain.
\end{proof}

\paragraph{A common explicit counterexample.}
For \((N,M,s)=(3,5,3)\), the table lists every admissible
multiplicity triple and the polynomial coefficient; weights not
listed have zero coefficient.
\begin{center}
\begin{tabular}{clrrrr}
\toprule
\(w\) & \((a,b,c)\) & \([t^0]Q\) & \([t]Q\) & \([t^2]Q\) & \(Q(1)\)\\
\midrule
2 & \((3,2,0)\)               & 1 & 1 & 0 & 2\\
3 & \((2,3,0),(3,1,1)\)       & 2 & 3 & 1 & 6\\
4 & \((2,2,1),(3,0,2)\)       & 2 & 3 & 1 & 6\\
5 & \((1,3,1),(2,1,2)\)       & 2 & 4 & 2 & 8\\
6 & \((1,2,2),(2,0,3)\)       & 2 & 3 & 1 & 6\\
7 & \((0,3,2),(1,1,3)\)       & 2 & 4 & 2 & 8\\
8 & \((0,2,3)\)               & 1 & 2 & 1 & 4\\
\bottomrule
\end{tabular}
\end{center}
In particular,
\begin{align*}
 [t]B_{3,5,3}(q,t)&=q^2+3q^3+3q^4+4q^5+3q^6+4q^7+2q^8,\\
 B_{3,5,3}(q,1)&=2q^2+6q^3+6q^4+8q^5+6q^6+8q^7+4q^8.
\end{align*}
This also shows that failure of Conjecture~1 does not depend on
the unmarked specialization \(t=0\).

\section{An unbounded number of valleys}
\begin{theorem}\label{thm:many}
For \(s\geq3\), set \(N=3\) and \(M=s+\lceil s/2\rceil\).
For \(s+1\leq w\leq2s\) one has
\begin{equation}\label{eq:middle}
 Q_{M,s,w}(t)=
 \begin{cases}
 \lfloor s/2\rfloor A^2+A,&w\text{ even},\\
 \lceil s/2\rceil A^2,&w\text{ odd}.
 \end{cases}
\end{equation}
In particular there are at least \(\lfloor s/2\rfloor-1\) common
strict valleys in the coefficient sequences of
\([t]B_{3,M,s}(q,t)\) and \(B_{3,M,s}(q,1)\).
\end{theorem}
\begin{proof}
For these \(M,w\), the lower and upper endpoints in
\eqref{eq:interval} simplify to
\[
 L=\left\lceil\frac{w-s}{2}\right\rceil>0,\qquad
 U=\left\lfloor\frac{w}{2}\right\rfloor.
\]
Indeed, \(w\leq2s\leq2M-s\) guarantees
\(w-M\leq(w-s)/2\). Also \(U\leq s\) and
\(U\leq w-M+s\), the latter because
\(\lceil w/2\rceil\geq M-s\).
There are \(\lfloor s/2\rfloor+1\) admissible integers for even
\(w\), with the terminal contribution equal to \(A\);
for odd \(w\) there are \(\lceil s/2\rceil\) admissible integers
all contributing \(A^2\). Formula \eqref{eq:middle} follows.

If \(s\) is even, the coefficient of \(t\) in the even-\(w\)
polynomial exceeds the corresponding odd-\(w\) coefficient by one;
at \(t=1\) the difference is two. If \(s\) is odd, the same
differences hold in the opposite direction. Thus the distinct
integers
\[
 w=s+3+2j,\qquad 0\leq j<\lfloor s/2\rfloor-1,
\]
are strict valleys in both sequences. Each has both neighbors inside
the prescribed range. The lower bound grows without limit. For
\(s=3\) this second bound is vacuous; Theorem~\ref{thm:first} still
gives a strict valley.
\end{proof}

\section{Formal verification and scope}
The Lean 4 project represents each original multiplicity vector as
a function from \(\{0,\ldots,N-1\}\) to \(\{0,\ldots,s\}\), and
each overline marking as a subset of its occupied positive sizes.
The exact weight and cardinality filters implement \eqref{eq:count}
without an oracle or assumed counting formula. It proves the
specialization \(t=1\), exact support bounds, the bijective
interval reduction, and the two all-\(s\) coefficient formulas.
The nonnegative sequences are allowed trailing zeros, and the
formal padding lemma proves that this does not change unimodality.
The principal declaration names are:
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.49\linewidth}
 >{\raggedright\arraybackslash}p{0.45\linewidth}@{}}
\toprule
Lean declaration (namespace \texttt{Ghemit}) & Meaning\\
\midrule
\texttt{weighted3}, \texttt{specialize\_t\_one} & Original coefficient semantics and bijection\\
\texttt{first\_weighted}, \texttt{first\_valleys} & Theorem~\ref{thm:first}, all \(s\geq3\)\\
\texttt{full\_original\_conjecture1\_false} & Negation of the original doubly unimodal assertion\\
\texttt{full\_original\_conjecture2\_false} & Negation of the original unimodal specialization\\
\texttt{literal\_witness\_table} & Complete bivariate counterexample table\\
\texttt{middle\_weighted}, \texttt{many\_valleys} & Theorem~\ref{thm:many}, cardinality lower bound\\
\bottomrule
\end{tabular}
\end{center}
The project is pinned to Lean 4.19.0 and its compatible Mathlib
commit. The supplied clean build, separate trust-zero source and
compiled-import checks, and their axiom reports cover the exact
unrestricted conjecture negations and both uniform families.
The only permitted dependencies are the standard Lean foundations.
The elementary mathematical proof above is independent of the
software checks. These disproofs concern bounded-multiplicity
overpartitions; they do not resolve the unrestricted Dousse--Kim
unimodality questions or invalidate the index-wise log-concavity
theorems in the cited literature.

\paragraph{AI-use disclosure.}
The research direction is Daniel Cahill's. The mathematical
development, formalization, independent computational checks and
preparation of this manuscript were AI-assisted. This is a draft
for human review; no external human peer review has been claimed.

\end{document}